\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Attachment Criteria and Cubic Reduction for SI-Orderings of Spanning Trees},pdfauthor={Robert Barritz},pdfsubject={Constructive attachment classes and a conditional reduction of graphic SIBO},pdfkeywords={graphic matroids, spanning trees, bispanning graphs, SI-orderings, attachment, cubic reduction}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\cC}{\mathcal C}
\newcommand{\comp}{\operatorname{comp}}
\newcommand{\degA}{\deg_A}

\title{Attachment Criteria and Cubic Reduction\\for SI-Orderings of Spanning Trees}
\author{Robert Barritz}
\date{10 October 2026\quad\textnormal{Preprint 0.2}}
\begin{document}
\maketitle
\begin{abstract}
A subsequence-interchangeable ordering of two spanning trees permits exchanging
every consecutive block of matched edges. We study the inherited attachment
operation that subdivides an edge and joins the new vertex to an old vertex
by an edge of the opposite color. We give exact interval tests for this
operation and constructive sufficient conditions covering both colors and
every old attachment vertex. A computer-assisted theorem covers arbitrary
FIRST-tree subdivisions of every six-vertex core, with ordinary spokes
ending at original core vertices; it implies attachment coverage for simple
atomic 3-connected pairs with at most five wide source-tree cuts.
Two further arbitrary-rank constructions use an acyclic two-root certificate
and an interval-blocked cyclic family. Finally, physical tight-set and
two-separation decompositions reduce any minimum counterexample to graphic
subsequence-interchangeable base orderability to a simple atomic
3-connected graph with at least four cubic vertices and specified
obstructions at every cubic smoothing. A complete-parent-bank entry
statement for this residual class is sufficient to settle the conjecture,
but remains unproved. The results provide positive attachment classes and
a conditional reduction, not a proof of unrestricted attachment coverage
or graphic SIBO.
\end{abstract}

\section{Introduction}
Let $A$ and $B$ be edge-disjoint spanning trees on the same finite vertex
set $V$. A paired ordering $((a_1,b_1),\ldots,(a_r,b_r))$, $r=|V|-1$,
is \emph{subsequence-interchangeable} if replacing $b_i,\ldots,b_j$ in
$B$ by $a_i,\ldots,a_j$ gives a spanning tree for every $i\le j$.
Baumgart introduced this property in his study of bispanning graphs and
constructed such orderings for wheel decompositions~\cite{baumgart}.
The conjecture that every graphic basis pair admits an SI-ordering remains
the motivating existence problem; its connection with proximity for
group-labeled matroids is explained in~\cite{garamvolgyi,horsch}.

The distinction between a word and its matching is essential. A query may
fail in one SI word and work after reordering, or require a different
supported matching. The \emph{complete bank} means all SI words, across
all matchings and all ordering components. None of the existence statements
below assumes connectivity of this bank.

Our attachment operation replaces a physical edge $uv$ by $uz,zv$ and
adds an opposite-color edge $zw$. We ask for an SI word obtained from
\emph{some} parent word by retaining one half at the old token and inserting
the other half with the new cap edge. The parent word, its matching, the
retained half and the insertion gap may all depend on $(uv,w)$.
This inherited statement is stronger than SI existence for the child.
Failure of a particular inherited construction is not failure of child SI.

The main positive results are a six-core expansion theorem
(Theorem~\ref{thm:s6}), its five-wide consequence
(Corollary~\ref{cor:wide}), a two-root directed certificate
(Theorem~\ref{thm:rv}), and a cyclic path family
(Theorem~\ref{thm:fk}). The main reduction is
Theorem~\ref{thm:residual}: a minimal non-SI pair lies in a precisely
defined cubic residual class. The final sufficient statement
$E_{\cC}$ concerns a single inherited entry selected from the union of
its cubic parent banks. That selection statement remains open.

\section{Physical interval and attachment tests}\label{sec:calculus}
Edges have distinct physical labels. In particular, opposite-color copies
with the same endpoints are different edges. Every tree test counts
physical edges before testing connectivity. Loops are excluded.
Write
\[
 W=((a_1,b_1),\ldots,(a_r,b_r)),\qquad
 T_I=(B\setminus\{b_i:i\in I\})\cup\{a_i:i\in I\},
\]
where $I$ is an interval and $T_\varnothing=B$.
The source is always $B$; we call $A$ FIRST and $B$ SECOND where this clarifies
the attachment direction. Reversing an entire word preserves SI.
Interchanging source and destination is not an implicit symmetry.

\begin{definition}\label{def:k}
A pair has \emph{inherited attachment coverage}, denoted $K(A,B)$, if,
for every physical edge $e=uv$ of either color and every old $w\in V$,
the attached pair has an inherited SI word as described above.
The endpoints $w=u,v$ are included. An opposite-color parallel pair in
the child retains its two physical labels.
\end{definition}

Let $P$ be the old target token and $M$ the inserted token.
For an $A$ target, retaining endpoint $u$ changes $P$ to $(uz,b_P)$
and inserts $(vz,wz)$. For a $B$ target it changes $P$ to $(a_P,uz)$
and inserts $(wz,vz)$.

\begin{lemma}[Exact four-state test]\label{lem:states}
Fix an SI parent word, retained endpoint $u$, and insertion gap.
The inherited child word is SI exactly when, for every active projected
old interval $I$, $u$ and $w$ lie in different components of $T_I-e$.
The active membership pattern is $P\in I$, $M$ unselected for an $A$
target, and $M$ selected, $P\notin I$ for a $B$ target.
The latter includes $I=\varnothing$.
\end{lemma}
\begin{proof}
Deleting $M$ from a child interval gives an old interval or the empty set.
The four membership patterns give the following graphs:
\begin{center}
\begin{tabular}{lll}
\toprule
$P,M$ selected & $A$ target & $B$ target\\
\midrule
neither & cap pendant & old $B$ edge subdivided\\
both & old $A$ edge subdivided & cap pendant\\
$P$ only & $T_I-e+uz+zw$ & pendant via $vz$\\
$M$ only & pendant via $vz$ & $T_I-e+uz+zw$\\
\bottomrule
\end{tabular}
\end{center}
The automatic cases preserve treehood. In the exceptional case $e$ belongs
to the old tree, so $T_I-e$ has two components. The two new edges make
a tree precisely when they reconnect those components. This includes
endpoint caps and every physical parallel-edge distinction.
\end{proof}

For a marker immediately after $P$, the active FIRST intervals end at
$P$, and the active SECOND intervals begin immediately after $P$, including
the empty projection. For a marker immediately before $P$, the FIRST
intervals begin at $P$, and the SECOND intervals end immediately before it.
These are different interval families. The lemma tests any gap;
it does not replace all SECOND gaps by adjacent ones.

\begin{definition}
A token $p$ is \emph{left-ready} if no earlier $A$ edge crosses the source
cut $B-b_p$, and \emph{right-ready} if no later $A$ edge crosses it.
Its own $A$ edge crosses that cut by the singleton SI condition.
\end{definition}

\begin{lemma}[Ready and terminal attachments]\label{lem:ready}
Either physical edge of a one-sided ready token has an inherited
attachment for every old cap. Retain the endpoint opposite the cap in
$B-b_p$ and use the following gaps:
\begin{center}
\begin{tabular}{lll}
\toprule
Target & left-ready & right-ready\\
\midrule
FIRST & after $p$ & before $p$\\
SECOND & before $p$ & after $p$\\
\bottomrule
\end{tabular}
\end{center}
In particular this holds for a terminal token. A SECOND pendant edge at a
FIRST-degree-two vertex belongs to a ready token in every SI word.
\end{lemma}
\begin{proof}
For the left-ready FIRST case all active old intervals end at $p$.
Every other selected $A$ edge is internal to the two source shores.
After deleting $a_p$, the old tree therefore has exactly those shores
as components. The left-ready SECOND case uses only earlier selected
tokens and deletes the retained source edge $b_p$; it has the same shores.
Apply Lemma~\ref{lem:states}; reversal gives the right-ready cases.
A first token is left-ready and a last token is right-ready.
For the pendant claim, exactly two $A$ edges cross the singleton source
cut. One must be the pendant edge's mate. The other lies on only one
side of its token.
\end{proof}

\section{Core-capped expansions}\label{sec:expansion}
This section supplies the arbitrary-length part of the computer-assisted
result. The finite qualification in Section~\ref{sec:six} supplies its seeds.

Fix an SI seed word on $S$ and orient $a_p=u_pv_p$.
Let $\phi_p:S\to\{0,1\}$ be the shore map of $B_0-b_p$, with
$\phi_p(u_p)=0$ and $\phi_p(v_p)=1$.
A cap $c\in S$ is \emph{left-good} at $p$ if its component relative to
$u_p,v_p$ in every $T_{[i,p]}-a_p$ agrees with $\phi_p(c)$.
It is \emph{right-good} when the same holds in every $T_{[p,j]}-a_p$.
Endpoints are good on both sides. Lemma~\ref{lem:states} identifies these
predicates with the two source-forced adjacent FIRST lifts.

For an allowed cap alphabet $C_p\subseteq S$, call a token left-compatible
or right-compatible if every allowed cap is good on that side.
Call it cap-complete if every allowed cap is good on at least one side.
Readiness implies compatibility with the entire seed alphabet; compatibility
on a restricted alphabet need not imply readiness.

Replace $u_pv_p$ by an arbitrary path
$x_0=u_p,x_1,\ldots,x_k,x_{k+1}=v_p$, and give every ordinary $x_i$ its
actual source spoke $x_ic(x_i)$, where $c(x_i)\in C_p$.
Give $x_i$ bit $\phi_p(c(x_i))$, with endpoint bits $0,1$.
Choose a $0$-to-$1$ transition $x_tx_{t+1}$ as the \emph{root segment},
and match it to $b_p$. Match each other segment outward from that root
to the source spoke at its ordinary tail. This makes two outward rays.

For each nonempty ray inspect its root-adjacent cap only.
If that cap is left-good, place the whole ray after the root, in
far-to-near order. If right-good, place the whole ray before the root,
in near-to-far order. A cap good on both sides permits either choice.
Ray lists on the same side are merged preserving each list's order.
In a pure left-compatible block place both rays after the root;
in a pure right-compatible block place both before it.

\begin{lemma}[Exact ordinary forest]\label{lem:forest}
For every selected set of ordinary tokens, their chosen outward FIRST
edges and unselected source spokes form a forest with exactly one seed
vertex in each component. Contracting that forest preserves the treehood
of the complete physical interval graph.
\end{lemma}
\begin{proof}
A selected outward edge moves strictly away from its path root.
Following such edges terminates at an original endpoint, or at an
unselected ordinary vertex whose source spoke ends at its actual seed cap.
Thus every ordinary vertex has one outgoing edge, reaches a seed vertex
and belongs to no directed cycle. An undirected cycle in such a functional
digraph would be directed. Each component has one seed root.
Disjoint path interiors and seed-only caps allow all path forests to be
combined. Forest contraction preserves physical cycles, disconnection,
loops and multiplicities, and hence treehood.
\end{proof}

\begin{lemma}[Two frontiers]\label{lem:frontiers}
In a contiguous interval containing a root, its effective endpoint on
each ray is either the original endpoint or the ray's initial cap.
The two effective root endpoints have opposite source bits.
\end{lemma}
\begin{proof}
A before-ray contributes a suffix of its near-to-far list; an after-ray
contributes a prefix of its far-to-near list. In either case the
root-adjacent token is selected only when the whole ray is selected.
Otherwise that initial vertex follows its source spoke.
The chosen $0$-to-$1$ transition makes the left endpoint and its initial
cap have bit zero, and the right endpoint and its initial cap bit one.
Later caps never become root frontiers.
\end{proof}

\begin{theorem}[Simultaneous compatible blocks]\label{thm:blocks}
Assign the seed tokens modes $L^sU^\epsilon R^t$, where
$\epsilon\in\{0,1\}$. Every $L$ token is left-compatible, every $R$
token right-compatible, and the optional $U$ token cap-complete on its
allowed alphabet. The root-and-rays construction, concatenated in seed
order, is SI for every finite choice of the prescribed cap words.
\end{theorem}
\begin{proof}
Contract the ordinary forest of Lemma~\ref{lem:forest}.
Selected roots form an old interval $[i,j]$ or the empty set.
No root gives $B_0$. One root gives $B_0-b_p$ plus an edge joining opposite
source shores, by Lemma~\ref{lem:frontiers}.

If $i<j$, every interior block is fully selected and contracts to its
original $A$ edge. At the first root only an $R$ or $U$ block can be partial:
an $L$ root begins its block, and reaching a later root selects it all.
At the last root only an $L$ or $U$ block can be partial.
The mode order and uniqueness of $U$ prohibit two distinct partial
boundaries. There is at most one changed old edge.

If the changed edge is at $i=p$, every after-ray is fully selected.
Its effective endpoints are original endpoints or right-good initial caps,
so are in opposite components of $T_{[p,j]}-a_p$.
If the changed edge is at $j=p$, the same argument uses left-good caps
and $T_{[i,p]}-a_p$. The replacement reconnects the two-forest.
Restore the contracted forest. Every physical interval is a tree.
\end{proof}

\begin{lemma}[Protected targets]\label{lem:shield}
A pure $L$ root at the first seed position, or pure $R$ root at the last,
remains ready after expansion. An interior pure $L$ or $R$ target remains
ready if every forbidden seed path has both endpoints and every allowed
cap in a single shore of $B_0-b_{\rm target}$; forbidden means earlier
paths for $L$ and later paths for $R$.
A ready original-source-mated root covers every segment of its original
FIRST path.
\end{lemma}
\begin{proof}
In the interior case every ordinary vertex belongs to the final source
shore of its actual cap. Thus every segment of a forbidden path is internal
to its source shore. The target's own rays lie on its permitted side.
The endpoint cases are immediate.

For a path with $k$ ordinary vertices, the $k$ pendant source spokes must,
by singleton feasibility, be matched to $k$ distinct incident path segments.
Exactly one of the $k+1$ segments is matched to an original source label.
Every other segment, and each spoke, is ready by Lemma~\ref{lem:ready}.
Hence protecting that unique root covers the entire physical path.
This counting remains valid if one actual ordinary vertex is retained
in a larger seed. The protected segment must be the original-source-mated
one, not the segment paired to its ordinary spoke.
\end{proof}

\section{The six-core qualification and five-wide theorem}\label{sec:six}
\begin{theorem}[Six-core ready cover, computer-assisted]\label{thm:s6}
Let $A_0,B_0$ be any ordered pair of physical spanning trees on a
six-vertex set $S$. Replace each FIRST edge by an arbitrary finite path
with mutually disjoint interiors. At each ordinary vertex $x$ add its
prescribed SECOND spoke $xc(x)$ with $c(x)\in S$, and retain $B_0$.
There are at most ten SI words such that every final physical edge belongs
to a ready token in at least one word. In particular the resulting pair
satisfies $K(A,B)$, for both colors and every final old cap vertex.
No initial SI, simplicity, atomicity or connectivity premise beyond the
two trees is required.
\end{theorem}
The restriction $c(x)\in S$ applies to construction spokes. A subsequent
queried attachment cap may be \emph{any} old vertex, including an ordinary
vertex. There is no bound on subdivision length, cap changes or matching
reselection.

\begin{lemma}[Complete finite seed qualification]\label{lem:qualification}
For all ordered six-vertex tree pairs and all ten original colored targets,
there is either a direct protected compatible seed word, or a collection
of positive one-ordinary-vertex occurrence seeds together with a protected
compatible seed for their exact no-occurrence complement alphabets.
The compatible seed modes are $L^*R^*$ or $LU R^3$, with the target pure.
\end{lemma}
\begin{proof}[Computer-assisted proof]
There are $6^4=1296$ labeled trees and $1\,679\,616$ ordered pairs.
Simultaneous vertex permutation preserving the ordered colors has
$2460$ pair orbits. The supplied catalogue contains each representative's
entire SI bank, with physical opposite-color coincidences retained.
The exact finite qualification is:
\begin{center}
\begin{tabular}{lr}
\toprule
Object & Count\\
\midrule
Pair orbits & $2460$\\
SI words, summed over representatives & $268\,452$\\
Singleton-feasible / SI-realized matchings & $4296\;/\;3195$\\
Orbits with all ten direct endpoint targets & $2335$\\
Original target rows / direct rows & $24\,600\;/\;24\,368$\\
Remaining rows / positive occurrence certificates & $232\;/\;2885$\\
No-occurrence shield / compatible / flexible rows & $147\;/\;80\;/\;5$\\
Uncertified branches & $0$\\
\bottomrule
\end{tabular}
\end{center}
These word and matching totals are representative sums, not totals over
all labeled pairs.

For an uncovered target and each original path $j$, the data list positive
trigger letters $P_j\subseteq S$. If some listed cap occurs on the
actual path, retain one such physical vertex in the seed. Its two path
stretches and actual source spoke are unchanged, and its listed SI seed
word protects the unique original-source-mated target.
Every omitted vertex still has an original cap in $S$.
Otherwise the cap word on path $j$ lies in $(S\setminus P_j)^*$.
This is an exhaustive case partition regardless of whether additional,
unlisted useful seeds exist. The complement branches are covered by the
147 shields, 80 compatible schedules and five flexible schedules.

The last five schedules have source edges indexed as
$(03,05,12,14,23)$, target $A_4=45$, and the following data.
A word $x/y$ lists the FIRST and SECOND edge indices in corresponding
token order:
\begin{center}\small
\begin{tabular}{rllll}
\toprule
ID & Indexed FIRST edges & Word & $L$-bad caps & $R$-bad caps\\
\midrule
2297 & $01,04,13,24,45$ & $41023/13042$ & $\{5\}$ & $\{2\}$\\
2379 & $01,13,15,25,45$ & $42301/32104$ & $\{4\}$ & $\{0,3\}$\\
2380 & $02,13,15,25,45$ & $42301/32104$ & $\{4\}$ & $\{3\}$\\
2410 & $01,04,24,34,45$ & $41032/13042$ & $\{5\}$ & $\{2,3\}$\\
2445 & $04,15,25,34,45$ & $40312/10324$ & $\{5\}$ & $\{1,2\}$\\
\bottomrule
\end{tabular}
\end{center}
The target is first-$L$, position two is flexible, and the last three
positions are $R$-ready. The bad sets refer to the flexible token and
are disjoint, so every original cap is good on at least one side.

Coverage and predicates are checked by independently organized programs.
The producer uses five-edge subsets, source-tree shapes and automorphisms.
The independent checker decodes all Prüfer words and explicitly covers
the full Cartesian square by the 720 simultaneous relabelings of each
representative, rejecting omissions and overlaps. It reconstructs paired
prefixes, rejecting only a completed non-tree interval, and compares the
\emph{exact sets} of SI words, not merely counts. Literal edge-count and
connectivity tests then recompute readiness and all monotone splits.
A separate checker verifies all positive retained-vertex seeds and exact
complement alphabets. Another constructs every prescribed adjacent FIRST
child to check all cap-compatibility entries, including negative entries.
The final checker validates the five flexible profiles and every one of
the 24,600 branching rows. It does not replace the earlier checkers.
The programs and data form the load-bearing finite certificate supplied
with this paper.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:s6}]
For each original FIRST path and each original SECOND edge, choose the
appropriate branch of Lemma~\ref{lem:qualification} from the actual cap
words. Expand its seed by Theorem~\ref{thm:blocks}.
Lemma~\ref{lem:shield} protects its target. Each original FIRST path's
other segments and every ordinary source spoke are ready automatically.
At most ten chosen words therefore cover every final physical edge.
Apply Lemma~\ref{lem:ready} after the full parent has been constructed,
at the actual queried cap. No query marker is transported through later
subdivisions.
\end{proof}

\paragraph{Certificate-to-expansion guide.}
The finite catalogue covers all $2460$ ordered core orbits and $24\,600$
target rows. For each of the $232$ nondirect rows, a listed positive
occurrence selects a retained-vertex seed; otherwise the actual cap words
belong to its exact no-occurrence complement. That complement is handled
by one of the $147$ shields, $80$ compatible schedules or five flexible
schedules. Theorem~\ref{thm:blocks} expands the selected seed with its
$L^*$, optional $U$, and $R^*$ blocks at arbitrary path length.
Lemma~\ref{lem:shield} protects the original-source-mated segment;
other ordinary segments and construction spokes are ready. Selecting
one word for each of the ten original colored targets yields the ready
cover, and Lemma~\ref{lem:ready} then covers every physical attachment
query, with its cap at any old vertex. Construction spokes throughout
this argument still have caps at original seed vertices.

In the supplement, the directory
\path{support/six_core/PRIORITY7_05/data/} contains
\path{six_core_catalogue.json}, \path{one_vertex_triggers.json},
\path{cap_compatible_schedules.json}, \path{one_exception_carriers.json}
and \path{coverage_ledger.json}. These identify the complete banks,
positive occurrences, compatible schedules, five flexible profiles and
row-by-row coverage. From a fresh extraction, the single command
\texttt{python VERIFY.py --output verification\_run} replays all finite
checking stages and both family controls, in normal and optimized Python.
This command checks the finite premise; the preceding proofs provide
its arbitrary-rank consequences.

A source cut is \emph{wide} when more than two physical FIRST edges cross it.
The following bounds the number of wide cuts, not their individual widths.
\begin{definition}
A two-tree pair is \emph{atomic} if no proper vertex set $U$ with
$2\le|U|<|V|$ has $2|U|-2$ induced physical edges. Since each tree
induces at most $|U|-1$ edges, equality is equivalent to both induced
color graphs being trees.
\end{definition}

\begin{corollary}[At most five wide cuts]\label{cor:wide}
Every simple atomic 3-vertex-connected two-tree pair with at most five
wide source cuts has an SI word and satisfies $K(A,B)$.
\end{corollary}
\begin{proof}
Let $U,W$ be the source shores of a cut and let $d$ count crossing FIRST
edges. The induced edge total on the two shores is $2|V|-3-d$.
If both shores have at least two vertices, atomicity bounds this by
$(2|U|-3)+(2|W|-3)=2|V|-6$, so $d\ge3$.
A nonwide cut therefore isolates a source leaf $x$.
Three-connectivity gives total degree at least three, so $\degA(x)=2$.

Remove all such source leaves and suppress their FIRST-degree-two
vertices along the FIRST tree. Their source neighbors survive: two
leaves of a tree on at least three vertices cannot be adjacent.
If $h$ wide source labels survive, the retained source tree has
$h+1$ vertices. The retained FIRST graph is also a tree.
Every deleted source cap belongs to this original retained set.
The original pair is precisely the core-capped expansion just treated.
The core need not remain simple, atomic or 3-connected.

For $h=5$ apply Theorem~\ref{thm:s6}. For smaller cores, pad to six vertices
with common pendant FIRST/SECOND physical pairs, leaving their FIRST edges
unsubdivided. Each padding pair is forced into one token by singleton
feasibility. Every interval contains exactly one physical copy of its
pendant edge. Delete those tokens and contract the pendant edges.
An interval of the remaining word is the contraction of the contiguous
span of its surviving endpoint tokens in the padded word.
The same contraction in a literal child preserves the actual target,
cap, retained half and projected insertion gap.
Thus both SI and inherited attachments descend through this particular
padding operation. No general SI heredity under smoothing is assumed.
\end{proof}

\section{A two-root directed attachment certificate}\label{sec:rv}
The next construction permits repeated crossings between two source
forest components. It is a sufficient certificate, with no claim that
every pair admits it.

Delete one exceptional FIRST edge $\rho a$ and one exceptional SECOND
edge $b\sigma$. Suppose the resulting forests each have one component
at each of the same two roots $\rho,\sigma$. Orient all ordinary edges
toward their respective roots; at each nonroot $v$, match its outgoing
FIRST and SECOND edges. Match the exceptional edges as token $*$.
Assume $\rho,\sigma,a,b$ are distinct.

Let $H$ be the union of ordinary directed arcs and assume it is acyclic.
Write $R,S$ for the SECOND forest components rooted at $\rho,\sigma$,
respectively. Require $a\in S$.
Let $D$ be the tails on the SECOND path from $b$ to $\rho$, and require
every FIRST head at a tail in $D$ to lie in $R$.
Let $C$ be the tails on the FIRST path from $a$ to $\sigma$.
Require $C\cap D=\varnothing$.
Write that path as $c_1=a,c_2,\ldots,c_k$ before $\sigma$, and put
\[
 P=V\setminus(\{\rho,\sigma\}\cup C\cup D),\qquad C_S=C\cap S,
\]
\[
 R_0=R\setminus(\{\rho\}\cup D),\qquad
 S_0=S\setminus(\{\sigma\}\cup C_S).
\]

\begin{lemma}[Two word grammars]\label{lem:rvwords}
Each word of either form
\[
 (D,*,c_k,\ldots,c_1,P),\qquad (D,*,R_0,C_S,S_0)
\]
is SI. Each unnamed block can be permuted arbitrarily and independently.
\end{lemma}
\begin{proof}
For any selected ordinary tokens, every nonroot has one outgoing chosen
arc. Acyclicity of $H$ makes the chosen graph a forest with exactly one
of the two roots per component.

If $*$ is absent from an interval in the first word, the interval lies
in $D$ or after $*$. In the first case selected FIRST heads in $D$ remain
in $R$, while $S$ retains its source arcs. In the second case the entire
source $b$-to-$\rho$ path is unchanged. In both cases $b$ reaches $\rho$,
and the retained exception $b\sigma$ joins the roots.
If $*$ is selected, the reverse connector block ensures that the chosen
route from $a$ reaches $\sigma$: it first follows unselected source arcs
within $S$, or meets a selected terminal segment of the FIRST connector.
Once an interval reaches $P$, the entire connector is selected.
Hence $\rho a$ joins the roots.

The second word has the same argument for intervals before $*$.
An interval after $*$ leaves all of $D$ unchanged.
For a selected $*$ ending before $C_S$, $a$ follows source arcs in $S$
to $\sigma$. Once the interval enters $C_S$, every $R_0$ token is
selected. Any FIRST connector excursion into $R$ therefore follows its
entire connector segment and returns to $S$, rather than
terminating at $\rho$ or $D$: the connector contains neither root
$\rho$ nor a tail of $D$. If the interval enters $S_0$, all connector
tails are selected. Thus $a$ again reaches $\sigma$.
This checks both acyclicity and the exceptional edge's connection.
\end{proof}

\begin{theorem}[Full two-root attachment coverage]\label{thm:rv}
Every pair with the preceding certificate has an SI word and satisfies
$K(A,B)$, using the certificate matching for all queries.
The order and retained half may depend on the query.
\end{theorem}
\begin{proof}
Tokens in $D$ can be first in the first grammar; tokens in $P$ can be
last. Lemma~\ref{lem:ready} handles their two physical targets.

For an ordinary connector tail $q$, let
$r=p_A(q)$ and $c=p_B(q)$, and let $U_q$ be its SECOND-forest subtree.
The following orders in the second grammar and adjacent gaps suffice.
Here first and last mean within the indicated block.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Tail / cap & Place $q$ & FIRST / SECOND gap & Retain\\
\midrule
$q\in R,w\in S$ & first in $R_0$ & after / before & $q$\\
$q\in R,w\in R$ & last in $R_0$ & before / after & $q$ if $w\notin U_q$\\
$q\in S,w\in R$ & last in $C_S$ & before / after & $q$\\
$q\in S,w\in S$ & first in $C_S$ & after / before & $q$ if $w\notin U_q$\\
\bottomrule
\end{tabular}
\end{center}
In the two omitted alternatives $w\in U_q$, retain $r$ for FIRST
and $c$ for SECOND.

We verify the component tests. Deleting $q$'s chosen outgoing ordinary
edge makes a \emph{three}-root forest at $\rho,\sigma,q$.
The alternative head cannot reach $q$ through ordinary arcs, since that
would give a directed cycle in $H$.

For $q\in R,w\in S$ placed first, active FIRST intervals ending at $q$
or active SECOND intervals ending before it use source arcs throughout
$S$. Hence $w$ reaches $\sigma$. No later connector tail is selected;
the exception, when selected, joins $\rho$ to $\sigma$, and the
deleted $q$ edge leaves $q$ separate. Retaining $q$ is valid.
For $q\in R,w\in R$ placed last, active intervals begin at or after
$q$. With $*$ absent, all other tails in $R$ use source arcs and
$b\sigma$ joins $\rho$ to $\sigma$.
The $q$ component contains precisely the $R$ vertices in $U_q$; the
alternative head is outside it by acyclicity.
For $q\in S,w\in R$ placed last, active intervals beginning at or after
$q$ leave all $R$ source arcs, including the path from $b$, unchanged.
The exception therefore joins $\rho$ to $\sigma$, and $q$ is separate.

For $q\in S,w\in S$ placed first, no other $S$ connector tail occurs
in an active interval ending at or before $q$.
Every $S$ vertex reaches $q$ precisely when it lies in $U_q$, and
otherwise reaches $\sigma$. Without the FIRST exception, the alternative
head remains outside the $q$ component by acyclicity.
With the FIRST exception selected, all $R_0$ tails are selected.
Following the FIRST connector from the alternative head, including
any $R$ excursion, returns to an $S$ vertex outside $U_q$; otherwise
it gives a cycle in $H$. Thus that head reaches $\sigma$.
The exception may merge $\rho$ with $q$ or with $\sigma$, but
$q$ and $\sigma$ remain separate. The cap-subtree choice in the table
therefore reconnects the cut in all cases.

Finally use the first grammar for $*$ itself.
For target $\rho a$, insert after $*$; active intervals contain a suffix
of $D$ and $*$ but no connector, so after deleting the target the
ordinary components are $R,S$. Retain $a$ for $w\in R$, $\rho$
for $w\in S$. For target $b\sigma$, insert before $*$; the active
projection is a suffix of $D$, possibly empty. Retain $\sigma$ for
$w\in R$, $b$ for $w\in S$.
Every active cut has now been checked. Lemma~\ref{lem:states} gives
the full physical children.
\end{proof}

A concrete family has vertices $\rho,\sigma,b,s_0,\ldots,s_m,
r_1,\ldots,r_m$, $m\ge1$. Set $a=s_0$.
The FIRST connector follows
$s_0,r_1,s_1,r_2,\ldots,r_m,s_m,\sigma$, and the other ordinary FIRST
edge is $b\rho$. SECOND ordinary edges join each $s_i$ to $\sigma$,
each $r_i$ to $\rho$, and $b$ to $\rho$.
Add exceptional edges $\rho s_0$ and $b\sigma$.
This meets the certificate with arbitrarily many connector excursions.
It illustrates the hypothesis; it does not assert certificate availability
or closure under arbitrary further attachments.

\section{An interval-blocked cyclic family}\label{sec:cyclic}
The preceding whole-DAG condition is sufficient, but some useful SI
grammars instead prevent an interval from selecting a directed cycle.
We give an explicit all-attachment example.

Let $k\ge3$, $h=2k$, and $V=\{0,\ldots,h\}$.
Take
\[
 B=\operatorname{path}(0,1,\ldots,h),
\]
\[
 A=\operatorname{path}(1,h,h-2,\ldots,8,4,6,3,0,2,5,7,9,\ldots,h-1).
\]
The high even block is empty when $k=3$, so the FIRST path is then
$(1,4,6,3,0,2,5)$.
Delete FIRST $25$ and SECOND $34$, and orient the two forests toward
roots $2,5$. Pair outgoing edges at ordinary tails, and pair $25,34$
as token $*$. The relevant ordinary tokens are
\begin{center}
\begin{tabular}{lll}
\toprule
Tail & FIRST & SECOND\\
\midrule
$0$ & $02$ & $01$\\
$1$ & $1h$ ($14$ if $k=3$) & $12$\\
$3$ & $03$ & $23$\\
$4$ & $46$ & $45$\\
$6$ & $36$ & $56$\\
$8$, if present & $48$ & $78$\\
even $v\ge10$ & $v(v-2)$ & $v(v-1)$\\
odd $v\ge7$ & $v(v-2)$ & $v(v-1)$\\
\bottomrule
\end{tabular}
\end{center}
Put $E=(8,10,\ldots,h)$ and $O=(7,9,\ldots,h-1)$, omitting empty
lists, and let $W=(1,4,E,0,3,*,6,O)$.

\begin{lemma}[Cyclic interval grammar]\label{lem:fgrammar}
Every token permutation satisfying $3,4<*$, $*<6$, and placing $0$
strictly between $1$ and $3$ is SI.
\end{lemma}
\begin{proof}
The union of ordinary directed arcs becomes acyclic on deleting $0$.
Indeed $1$ has no incoming arc except $0\to1$; higher arcs descend,
and the remaining routes from $4$ go to $5$ or $6$, then to $5$ or $3$,
then to $2$ or the deleted vertex $0$.
A directed cycle through $0$ requires FIRST tokens $1,3$ selected
and token $0$ unselected: it enters $0$ via $3\to0$, exits via
$0\to1$, and leaves $1$ along its FIRST edge.
Betweenness prohibits exactly that pattern on any interval.
The selected ordinary arcs therefore form a two-root forest.

When $*$ is selected, FIRST $25$ joins the roots.
When $*$ is absent, the interval is before or after $*$.
After it, $3,4$ use their source arcs and reach opposite roots.
Before it, $6$ is unselected; $4$ reaches $5$ directly or through $6$.
A selected $3$ reaches $0$ and then $2$, unless $0$ is unselected.
In that case betweenness forces $1$ unselected, giving
$3\to0\to1\to2$. Thus $3$ reaches $2$, and source $34$ joins the
ordinary components.
\end{proof}

\begin{theorem}[Full cyclic-family attachment coverage]\label{thm:fk}
Every pair in this family satisfies $K(A,B)$ with the displayed matching.
Exactly tokens $0$ and $*$ cannot be terminal in any SI order of
that matching. The attachment conclusion does not require terminality.
\end{theorem}
\begin{proof}
For $p\notin\{0,3,6,*\}$ move $p$ to the front of $W$.
For $p=3$ use $(3,0,1,4,E,*,6,O)$.
For $p=6$ use $(1,4,E,0,3,*,O,6)$.
Each obeys Lemma~\ref{lem:fgrammar} and makes $p$ terminal.
Lemma~\ref{lem:ready} handles both target colors and all caps.

For FIRST $02$ at token $0$, use $W$ with marker immediately after $0$.
Every active interval ends at $0$ and excludes $3$.
Deleting $02$ isolates vertex $0$: source $01$ and FIRST $03$ are absent.
Retain $0$ for every cap except $w=0$, where retain $2$.
For SECOND $01$ put the marker before $0$. Active old intervals are
suffixes of $(1,4,E)$, including empty. Both incident FIRST edges at
$0$ are absent, so deleting $01$ again isolates $0$.
Retain $0$ except at cap $0$, where retain $1$.

For $*$ write $W=(L,*,R')$, with $L=(1,4,E,0,3)$ and $R'=(6,O)$.
When ordinary selection is a suffix of $L$ and no token of $R'$ is
selected, vertices $0,2,3$ reach root $2$ and all vertices at least
$4$ reach root $5$. Vertex $1$ reaches $5$ only when all of $L$
is selected, and otherwise reaches $2$.
To see this, $6$ is unselected, $4$ reaches $5$, and higher routes
descend to $4,6,5$. A suffix selecting $3$ either selects $0$ or
leaves $1$ unselected. Selecting $1$ in a suffix selects all of $L$.

For FIRST $25$, put the marker after $*$ and retain $5$ for
$w\in\{0,2,3\}$, or $2$ for $w\ge4$.
For SECOND $34$, put the marker before $*$ and retain $4$ for
$w\in\{0,2,3\}$, or $3$ for $w\ge4$.
The preceding stable partition proves all active cut conditions.
At cap $1$, use the other side: FIRST marker before $*$, retaining $5$;
SECOND marker after $*$, retaining $4$.
Now active selections are prefixes of $R'$, all of $L$ is unselected,
and $1,3$ remain at root $2$ while $4$ remains at root $5$.
Lemma~\ref{lem:states} covers every other membership pattern.

Finally any terminal token has a tree co-singleton selection.
The selection omitting $0$ includes the directed cycle through
$1$, the descending even FIRST chain, $4,6,3,0$, and source $01$.
The selection omitting $*$ is $A-25+34$, which is not a tree since
$3,4$ lie in the same component of $A-25$.
Neither token can therefore be terminal in this matching.
Every other token was made terminal above.
\end{proof}

This is a fixed-matching terminal obstruction, not a complete-bank
attachment negative. The same matching nevertheless covers all queries
by the explicit arm choices. Nor does the existence of common roots
alone supply the whole-DAG hypothesis of Theorem~\ref{thm:rv}:
the displayed ordinary union has the cycle just used.

\section{Physical decompositions and cubic entry}\label{sec:reduction}
The reduction here concerns ordinary SI existence. It does not assume
full $K$ on a smaller pair merely because that pair has an SI word.

\begin{lemma}[Paired leaves and tight sets]\label{lem:tight}
SI words extend across a degree-two vertex, and combine across a proper
tight vertex set $U$ for which both $A[U]$ and $B[U]$ are trees.
The inner pair on $U$ and the contracted outer pair have fewer vertices.
\end{lemma}
\begin{proof}
A degree-two vertex is a leaf of each tree, with one edge of each color.
Delete it and insert those two physical edges as one token into any gap
of a smaller SI word. In every interval exactly one leaf edge is present;
deleting the pendant vertex leaves an old interval tree.

For a tight set, order an inner SI word before an outer SI word.
A global interval projects to an interval or empty in each block.
Its selected inner graph is a tree on $U$. Contract it.
The selected outer edges are precisely the certified quotient interval,
with their actual original endpoints restored before contraction.
The quotient is a tree, so its expansion is a tree.
The two factors are strictly smaller since $2\le|U|<|V|$.
\end{proof}

\begin{lemma}[Ordered two-separation gluing]\label{lem:twosum}
Let an atomic two-tree graph have a vertex separation with boundary
$\{u,v\}$ and two nonempty sides. Each side can be completed to a
smaller two-tree pair by adding one virtual $uv$ edge, of opposite
colors on the two sides. SI words on those smaller pairs combine to
a physical SI word on the original graph.
\end{lemma}
\begin{proof}
Write the side vertex counts as $n_1,n_2$, so $n_1+n_2=n+2$.
Atomicity bounds their induced edge counts by $2n_i-3$.
Their sum is at most $2n-2$, the total number of physical edges.
A physical $uv$ edge would be counted twice and contradict this bound.
Thus there is none, both bounds are equalities, and one color on each
side is a tree while the other is a two-component forest.
Those two components contain $u,v$ separately: a component missing
both boundary vertices would disconnect the whole color.
The deficient colors are opposite on the two sides, since each global
color is a tree. Add virtual $f=uv\in B_1$ and $g=uv\in A_2$.

In the two factor words, let $(a,f)$ and $(g,b)$ be their virtual tokens.
Replace them by the single physical token $(a,b)$.
Merge the prefixes before this bridge and the suffixes after it while
preserving each factor's order.
Any global interval projects to a factor interval or empty.
If the bridge is selected, the first factor lacks $f$ and the second
contains $g$; if unselected, the first contains $f$ and the second
lacks $g$. Exactly one factor has its virtual edge.
Delete that edge from its interval tree: its two components contain
$u,v$ separately. The other factor's tree connects them.
Their union is a tree on the actual original graph.
\end{proof}

\begin{proposition}[Structure of a minimum counterexample]\label{prop:minimal}
If a loopless physical two-tree pair with no SI word exists, one with
minimum vertex count is simple, atomic and 3-vertex-connected, and has
at least four degree-three vertices. Every cubic smoothing parent has
an SI word.
\end{proposition}
\begin{proof}
Rank-one pairs are SI. Lemma~\ref{lem:tight} excludes paired leaves
and proper tight sets. Same-color parallel edges cannot belong to a
tree; an opposite-color parallel pair induces a tight two-vertex set.
Thus the minimum pair is simple.
A cut vertex splits each color into trees on a proper side together
with the cut vertex, again giving a proper tight set.
A two-vertex separator is excluded by Lemma~\ref{lem:twosum} and minimality.
There is no simple atomic pair on three vertices, since it would need
four physical edges. Hence the remaining graph is 3-connected and
has minimum degree three.

The degree sum is $4n-4$. If $t$ vertices have degree three, all others
have degree at least four, and
$4n-4\ge3t+4(n-t)=4n-t$. Thus $t\ge4$.
At a cubic vertex $x$, one color has degree two and the other degree
one. Remove $x$, suppress its majority-color edges $xu,xv$ to a fresh
physical $f=uv$, and delete its minority leaf edge $xw$.
Both remaining color graphs are spanning trees on $n-1$ vertices;
physical parallels are permitted. By minimum vertex count this
smoothing parent has an SI word.
\end{proof}

We next exclude specified cubic geometries using \emph{any} SI word of
their smoothing parent.

\begin{lemma}[SECOND carrier]\label{lem:carrier}
In an SI word let $f=uv\in B$ have owner $p$, and let cap $w$ lie on the
source shore containing $u$. Let $X$ be a $B$-connected subset of that
shore containing $u,w$, and set $k=\comp(A[X])$.
There are exactly $k-1$ source edges of $B[X]$ whose FIRST mates are
not internal to $X$. If all their owners lie on one side of $p$,
the inverse attachment has an adjacent inherited SI word.
In particular $k\le2$ suffices for every SI word.
\end{lemma}
\begin{proof}
If a FIRST edge is internal to $X$, its singleton-feasible source mate
lies on its fundamental source path, also internal to $X$.
There are $|X|-k$ such FIRST edges, matched injectively to the
$|X|-1$ edges of $B[X]$. The remaining $k-1$ are exactly the stated
unsafe source edges. Their owners differ from $p$.

Retain endpoint $v$ and put the SECOND marker on the side of $p$
opposite all unsafe owners. The active old intervals are on that
side and exclude $p$, so no unsafe source edge in $B[X]$ is selected.
Every safe selected source edge is replaced by its internal FIRST mate.
In the old interval tree these give $|X|-1$ internal physical edges,
hence a tree on $X$; no other internal FIRST edge can have an outside mate.
In particular $u,w$ remain connected.
Deleting $f$ separates $v$ from $u,w$, so $vz,zw$ reconnect the
two components. Apply Lemma~\ref{lem:states}.
With at most one unsafe owner the one-sided condition is automatic.
\end{proof}

\begin{lemma}[FIRST local entry]\label{lem:firstlocal}
Let a cubic smoothing have FIRST target $f=uv$ and cap $w$.
Its inverse attachment inherits SI from every parent SI word if
$w$ is source-adjacent to either endpoint, or if both source distances
from $w$ to $u,v$ are at most two.
\end{lemma}
\begin{proof}
Suppose source $uw$ exists, with owner $q$, and let $p$ own $f$.
If $q\ne p$, retain $v$ and place the marker adjacent to $p$
toward $q$. Every active interval has $p$ at its endpoint and excludes
$q$, so source $uw$ is present. Deleting $f$ leaves $u,w$ connected
and $v$ separate; the route $vz,zw$ works.
If $q=p$, retain $u$. For an active interval $I$, the set
$J=I\setminus\{p\}$ is an interval or empty and
$T_I-f=T_J-uw$. Since deleting $uw$ separates $u,w$ in the tree
$T_J$, the replacement $uz,zw$ works on either adjacent side.

If there is no endpoint adjacency, the remaining hypothesis means both
distances are two. The source mate $b$ of $f$ lies on the fundamental
$u$-to-$v$ path, and hence on at least one length-two leg $h-y-w$,
where $h$ is $u$ or $v$. Let $g$ be that leg's other source edge.
Its owner differs from $p$. Retain $h$ and place the marker next to
$p$ toward $g$'s owner. An active interval $I$ excludes that owner;
$J=I\setminus\{p\}$ is certified and its tree contains both $b,g$.
The physical path $h-y-w$ in $T_J$ uses $b$, and
$T_I-f=T_J-b$. Thus deleting $b$ separates $h,w$ and the route
$hz,zw$ reconnects them. Inactive membership patterns follow
Lemma~\ref{lem:states}.
\end{proof}

\begin{definition}[Cubic residual class]\label{def:residual}
Let $\cC_{\rm geo}$ consist of the simple atomic 3-connected physical
two-tree pairs satisfying the following requirements at \emph{every}
cubic vertex $x$, in its exact smoothing parent $(A_x,B_x)$:
\begin{enumerate}
\item If $f=uv$ is FIRST and $w$ is the deleted minority neighbor,
$w$ is source-adjacent to neither endpoint and
$\max\{d_{B_x}(u,w),d_{B_x}(v,w)\}\ge3$.
\item If $f=uv$ is SECOND, let $u$ be the endpoint in $w$'s component
of $B_x-f$. Then
\[
 \kappa_x=\min_X\comp(A_x[X])\ge3,
\]
where $X$ ranges over all $B_x$-connected vertex sets in that source
shore containing $u,w$.
\end{enumerate}
No SI premise is included in the definition. A smoothing parent need
not be simple, atomic or 3-connected.
\end{definition}
The minimum exists: the source path from $u$ to $w$ is admissible.
It ranges over all connected carriers, not just one convenient choice.

\begin{theorem}[Residual cubic reduction]\label{thm:residual}
If some physical two-tree pair has no SI word, a vertex-minimal one
belongs to $\cC_{\rm geo}$, has at least four cubic vertices, and
every one of its cubic smoothing parents has an SI word.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:minimal} gives the structure and smaller-parent
SI words. If any cubic violated its residual predicate,
Lemma~\ref{lem:carrier} or Lemma~\ref{lem:firstlocal} would reconstruct
an SI word on the exact original pair, a contradiction.
\end{proof}

The exclusions are substantive. On $K_4$ take
$A=\{01,12,23\}$ and $B=\{02,03,13\}$.
Smoothing the SECOND-majority vertex $0$ gives
$A_x=\{12,23\}$ and $B_x=\{13,\text{fresh }23\}$ with cap $1$.
The source-connected carrier $X=\{3,1\}$ has two induced FIRST
components, so Lemma~\ref{lem:carrier} applies.
This example does not show that the residual class is empty.

\subsection{The remaining sufficient selection statement}
Consider the following statement:
\begin{quote}
$E_{\cC}$: For every $Q\in\cC_{\rm geo}$ whose every cubic smoothing
parent has an SI word, there are a cubic vertex $x$, a word from the
\emph{complete} physical SI bank of its parent, a retained half of the
fresh smoothing edge, and an insertion gap whose inherited inverse
attachment reconstructs exactly $Q$ as an SI word.
\end{quote}
This is not assumed in any preceding theorem.

\begin{theorem}[Conditional graphic SIBO]\label{thm:conditional}
If $E_{\cC}$ holds, every graphic matroid is subsequence-interchangeably
base orderable.
\end{theorem}
\begin{proof}
A vertex-minimal no-SI physical pair would satisfy exactly the
hypotheses of $E_{\cC}$ by Theorem~\ref{thm:residual}, contradicting
its conclusion. Thus all loopless physical complementary tree pairs
have SI words.

For arbitrary graphic bases discard edges belonging to neither basis
and work componentwise. The common edges form a forest $F$.
Contract it temporarily. No remaining base edge becomes a loop, since
that would make a cycle in its original basis with $F$.
In each quotient component the remaining two bases are disjoint
spanning trees; physical parallel edges remain distinguished.
Concatenate their SI words and restore every common edge as a fixed
token $(f,f)$. A global interval projects to an interval or empty in
each component, while each common edge remains present in either
token state. Expanding the actual forest restores a basis.
\end{proof}

The statement $E_{\cC}$ asks for one reconstruction somewhere in the
union of smaller banks. It is weaker in its requested coverage than
all-query $K$, but its output uses an inherited architecture.
We do not assert equivalence with graphic SIBO: an SI word of a child
need not project to an inherited parent witness.

\section{Verification, scope and research status}\label{sec:status}
The only load-bearing finite premise in the main theorems is
Lemma~\ref{lem:qualification}. Its finite domains are complete, and
Theorem~\ref{thm:blocks} supplies arbitrary length by a written
forest argument. The two-root and cyclic-family theorems have
arbitrary-rank written proofs; bounded literal replays corroborate
their constructors and physical query tables.

The supplement contains the six-core catalogue, positive occurrence and
compatible schedules, all five flexible carriers, exact coverage ledger,
producer and independently organized checking programs, and constructors.
A focused portable verifier requires the payload manifest, reconstructs
the finite qualification, and compares deterministic mathematical files
byte-for-byte in normal and optimized Python. The detailed proof companion
expands the finite seed interpretation and physical contraction steps.
Verification receipts distinguish source replays, new preparation runs,
incomplete attempts and independent implementation checks.
A finite replay does not certify the arbitrary-rank proofs.

The two-root grammar uses one matching but query-dependent words.
The six-core ready cover may use different matchings for different targets.
The cyclic family shows why terminalization in a chosen matching can fail
even when full attachment coverage holds. None implies that all supported
matching components meet every successful-query set. In particular
unrestricted atomic $K$, $E_{\cC}$ and graphic SIBO remain open.
There is no bound here on the switch size needed to find a successful
matching; the companion obstruction theorem~\cite{locality} shows why
such a restriction would require additional hypotheses.

\paragraph{AI assistance and assurance.}
This manuscript consolidates substantial OpenAI and Anthropic AI assistance
in proof development, searches, code and review. Robert Barritz directed
the research and publication; no personal technical assessment of these
proofs by the author is recorded. The source results received scoped AI
proof audits. The consolidated manuscript received a focused external AI proof audit
on 10 October 2026, with complete supplied replays and separately written
adversarial tests. It remains a research candidate; no human specialist
review or proof-assistant formalization is recorded. The preparation follows
AIM-R v2.4.2~\cite{aimr}. Literature checking is documented without
claiming exhaustive novelty clearance. Technical comments and corrections
may be submitted through \url{https://tally.so/r/XxVr7O}.


\begin{thebibliography}{9}
\bibitem{baumgart}
M. Baumgart. \emph{Ranking and Ordering Problems of Spanning Trees}.
Ph.D. thesis, Technische Universit\"at M\"unchen, 2009, Chapter 5.
\url{https://d-nb.info/999452185/34}.
\bibitem{horsch}
F. H\"orsch, A. Imolay, R. Mizutani, T. Oki and T. Schwarcz.
\emph{Problems on Group-Labeled Matroid Bases}.
ICALP 2024, LIPIcs 297, 86:1--86:20.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2024.86}{doi:10.4230/LIPIcs.ICALP.2024.86}.
Full version: \href{https://arxiv.org/abs/2402.16259}{arXiv:2402.16259}.
\bibitem{garamvolgyi}
D. Garamv\"olgyi, R. Mizutani, T. Oki, T. Schwarcz and Y. Yamaguchi.
\emph{Towards the Proximity Conjecture on Group-Labeled Matroids}.
ICALP 2025, LIPIcs 334, 85:1--85:17.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2025.85}{doi:10.4230/LIPIcs.ICALP.2025.85}.
\bibitem{locality}
R. Barritz. \emph{Sharp Nonlocality of Supported Attachment Repair in Bispanning Graphs}.
Companion preprint, 2026.
\href{https://doi.org/10.5281/zenodo.23283968}{doi:10.5281/zenodo.23283968}.
\bibitem{aimr}
R. Barritz. \emph{AI-Assisted Mathematical Research Standard}, AIM-R v2.4.2.
2026. \href{https://doi.org/10.5281/zenodo.23219997}{doi:10.5281/zenodo.23219997}.
\end{thebibliography}
\end{document}